\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Runge approximation on arbitrary open sets for parabolic equations and systems with coefficients that depend only on time},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\supp}{supp}
\newcommand{\Pad}{P^{\mathrm{ad}}}

\title{Runge approximation on arbitrary open sets\\ for parabolic equations and systems\\ with coefficients that depend only on time}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(Y\subseteq X\) be open sets in \(\RR\times\RR^n\), and let \(X_t\) and \(Y_t\) be their slices at the time \(t\). We consider parabolic equations and systems whose coefficients do not depend on \(x\) and prove for arbitrary open sets: every solution in \(Y\) is a limit, locally uniformly with all derivatives, of solutions in \(X\) if and only if there is no \(t\) for which a compact connected component of \(\RR^n\setminus Y_t\) is contained in \(X_t\). This is true for all systems with constant coefficients that are parabolic in the sense of Petrowsky, and for all semi-elliptic equations with constant coefficients for which the time is the only characteristic direction. It is also true for all parabolic equations \(\partial_tu+Q(t,D_x)u=0\) whose coefficients are complex and depend smoothly on the time, and for systems like \(\partial_tu=A(t)\Delta u+\sum_jB_j(t)\partial_ju+C(t)u\) for which all eigenvalues of \(A(t)\) are positive. For the heat equation the theorem is due to Diaz (1980). Gauthier and Tarkhanov did not accept one step of the proof, and since then it has been said in the literature that it has a gap. We show that the step is correct. The other theorems of this kind for open sets that we know need additional conditions on the sets. If there are compact components of the kind above, then one has to admit approximating functions with poles in \(X\setminus Y\), and we determine which sets of poles are sufficient. If the coefficients depend on the time, then the main difficulty is the growth of the solutions in \(Y\) near the times at which the slices change. We estimate it and show that it is compensated by the analyticity of the dual solutions with respect to \(x\). If the coefficients also depend on \(x\), then the condition is in general not sufficient.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

Let \(n\ge1\). We write the points of \(\RR\times\RR^n\) as \((t,x)\) and call \(t\) the time. For \(M\subseteq\RR\times\RR^n\) and \(t\in\RR\) let \(M_t\) be the set of all \(x\in\RR^n\) with \((t,x)\in M\). Let \(P\) be an \(N\times N\) matrix of linear differential operators in \(\RR\times\RR^n\) with smooth coefficients. A \emph{solution} in an open set \(Y\) is a function \(u\in C^\infty(Y)^N\) with \(Pu=0\). Limits of solutions are limits in \(C^\infty(Y)^N\), that is, locally uniform limits of all derivatives. For open sets \(Y\subseteq X\) we ask when every solution in \(Y\) is a limit of solutions in \(X\).

There is a simple obstacle. Let \(C\) be a compact connected component of \(\RR^n\setminus Y_t\) that is contained in \(X_t\). If \(P\) is parabolic, then the fundamental solution with a pole in \(\{t\}\times C\) and its derivatives are solutions in \(Y\), but they are not all limits of solutions in \(X\). We show that this is the only obstacle for two classes of operators whose coefficients do not depend on \(x\). If the coefficients depend on \(x\), then there can be other obstacles, see Section~\ref{sec:open}. Let \(D=-i\partial\).

\smallskip
(A) \emph{Constant coefficients.} Let \(P=P(D)\) have constant coefficients. We suppose that the polynomial \(p=\det P\) is semi-elliptic and that the time is its only characteristic direction. This means that there are integers \(1\le m_0<m\) with
\begin{equation}\label{e:semielliptic}
p(\tau,\xi)=\sum_{\frac j{m_0}+\frac{|\alpha|}m\le1}c_{j\alpha}\,\tau^j\xi^\alpha,\qquad
\sum_{\frac j{m_0}+\frac{|\alpha|}m=1}c_{j\alpha}\,\tau^j\xi^\alpha\ne0\quad\text{for }(\tau,\xi)\in(\RR\times\RR^n)\setminus\{0\} .
\end{equation}
The most important examples are the systems
\begin{equation}\label{e:system}
\partial_tu+Q(D_x)u=0,\qquad Q(\xi)=\sum_{|\alpha|\le2b}a_\alpha\xi^\alpha ,
\end{equation}
with complex \(N\times N\) matrices \(a_\alpha\) for which all eigenvalues of \(Q_{2b}(\xi)=\sum_{|\alpha|=2b}a_\alpha\xi^\alpha\) have a positive real part for \(\xi\in\RR^n\setminus\{0\}\). These are the systems of the first order in \(t\) that are \emph{parabolic in the sense of Petrowsky}. Here \(p(\tau,\xi)=\det(i\tau+Q(\xi))\), \(m_0=N\), \(m=2bN\), and the second sum in \eqref{e:semielliptic} is \(\det(i\tau+Q_{2b}(\xi))\). For \(N=b=1\) and \(Q(\xi)=|\xi|^2\) we get the heat equation. The systems of higher order in \(t\) that are parabolic in this sense also satisfy \eqref{e:semielliptic}. There \(m_0\) is the degree of \(p\) in \(\tau\), and \(m=2bm_0\); for \(N=1\) see \cite[p.~68]{HorII}. The operator \(\partial_t^2-\Delta^2\) satisfies \eqref{e:semielliptic} too, and it is not parabolic. The theorem is true for a larger class of operators with constant coefficients, see Remark~\ref{rem:larger}.

\smallskip
(B) \emph{Coefficients that depend on the time.} Let \(b\ge1\) be an integer and
\begin{equation}\label{e:operator}
P=\partial_t+Q(t,D_x),\qquad Q(t,\xi)=\sum_{|\alpha|\le2b}a_\alpha(t)\,\xi^\alpha ,
\end{equation}
where the \(a_\alpha\) are smooth functions on \(\RR\) with values in the complex \(N\times N\) matrices. Let \(Q_{2b}\) be the part of \(Q\) of degree \(2b\). We suppose that for every \(t\in\RR\) there are a homogeneous polynomial \(p\) of degree \(2b\) with complex coefficients and \(\re p(\xi)>0\) for \(\xi\in\RR^n\setminus\{0\}\), and numbers \(m_1,\dots,m_N>0\), such that
\begin{equation}\label{e:sameray}
\det\bigl(\lambda I-Q_{2b}(t,\xi)\bigr)=\prod_{j=1}^N\bigl(\lambda-m_j\,p(\xi)\bigr)\qquad(\lambda\in\CC,\ \xi\in\RR^n) .
\end{equation}
So the eigenvalues of \(Q_{2b}(t,\xi)\) are multiples of one polynomial, and the factors are positive and do not depend on \(\xi\). For \(N=1\) this means only that
\begin{equation}\label{e:parabolic}
\re Q_{2b}(t,\xi)>0\qquad(t\in\RR,\ \xi\in\RR^n\setminus\{0\}) .
\end{equation}
So (B) contains all parabolic equations of the first order in \(t\) whose coefficients depend only on \(t\). Examples for \(N>1\) are the systems
\[
\partial_tu=A(t)\Delta u+\sum_{j=1}^nB_j(t)\,\partial_ju+C(t)u
\]
for which all eigenvalues of \(A(t)\) are positive, all systems with the principal part \(p(t,D_x)I\), and for \(N=n\) the systems \(\partial_tu=\kappa_1\Delta u+\kappa_2\nabla\operatorname{div}u\), where \(\kappa_1>0\) and \(\kappa_1+\kappa_2>0\) depend on \(t\). There is no condition on the terms of lower order.

\smallskip
In both cases there is for every point \(q\) a fundamental solution \(E(\,\cdot\,;q)\) with the pole \(q\), an \(N\times N\) matrix with \(PE(\,\cdot\,;q)=\delta_qI\) that is smooth outside of \(q\). In (A) we have \(E(z;q)=E(z-q)\) with the matrix \(E\) of Lemma~\ref{lem:constfacts}. In (B) let
\begin{equation}\label{e:fundamental}
E(t,x;s,y)=(2\pi)^{-n}\int_{\RR^n}e^{i\langle x-y,\xi\rangle}\,U(t,s,\xi)\,d\xi
\end{equation}
for \(t>s\) and \(E(t,x;s,y)=0\) for \(t\le s\), where \(U(t,s,\zeta)\) is the matrix with \(\partial_tU=-Q(t,\zeta)U\) and \(U(s,s,\zeta)=I\).

\begin{theorem}\label{thm:main}
Let \(Y\subseteq X\) be open sets in \(\RR\times\RR^n\), and let \(P\) be as in \textup{(A)} or \textup{(B)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every solution in \(Y\) is a limit of solutions in \(X\) if and only if there is no \(t\in\RR\) for which a compact connected component of \(\RR^n\setminus Y_t\) is contained in~\(X_t\).
\item Let \(S\subseteq X\setminus Y\), and let \(\overline S\) be the closure of \(S\). Every solution in \(Y\) is a limit of functions
\begin{equation}\label{e:poles}
v+\sum_{q,\alpha}\partial_q^\alpha E(\,\cdot\,;q)\,c_{q,\alpha}
\end{equation}
with a solution \(v\) in \(X\) and a finite sum with \(q\in S\), multi-indices \(\alpha\) for the \(1+n\) variables and \(c_{q,\alpha}\in\CC^N\), if and only if the following holds. If \(t\in\RR\) and if \(C\) is a compact connected component of \(\RR^n\setminus Y_t\) that is contained in \(X_t\), then \(\{t\}\times C\) contains a point of \(\overline S\).
\end{enumerate}
\end{theorem}

Part (a) is the case \(S=\varnothing\) of (b). For the systems in (B) and in \eqref{e:system} derivatives with respect to the \(n\) space variables of \(q\) are enough in \eqref{e:poles}, because by Lemma~\ref{lem:facts}(a) the derivatives with respect to the time of \(q\) can be expressed by them. By (b) there is always a countable set \(S\) for which every solution in \(Y\) is a limit of functions \eqref{e:poles}, for example a countable dense subset of \(X\setminus Y\). For
\begin{equation}\label{e:slit}
X=\RR^2\setminus\{(0,0)\},\qquad Y=\RR^2\setminus(\{0\}\times[-1,1])
\end{equation}
the condition in (a) is satisfied, because the only compact component is \([-1,1]\) at the time \(t=0\), and \(0\notin X_0\). So every solution in the plane with the slit is a limit of solutions in the plane without the origin.

\subsection{What was known}

Runge \cite{Run85} proved such a theorem for holomorphic functions in the plane. Lax \cite{Lax56} and Malgrange \cite{Mal56} proved it for elliptic equations, where one has to look at the compact connected components of the complement of \(Y\) in the whole space. For the heat equation Jones \cite{Jon75} proved (a) for \(X=\RR\times\RR^n\), and Diaz \cite{Dia80} for arbitrary \(X\). (He states the condition in the form that every compact connected component of \(\RR^n\setminus Y_t\) contains a compact connected component of \(\RR^n\setminus X_t\). This is the same.) The proof of Diaz uses that the connected components of a certain set are products of an open set with an interval. In 2008 Gauthier and Tarkhanov \cite[Section~5]{GT08} wrote that this is not correct, that perhaps it is easily repaired, and that they do not know whether the theorem is true for the sets in \eqref{e:slit}. Since then it has been said in the literature that the proof has a gap \cite{Kal21,SV24}. But the connected components do have this form, because the solutions are real analytic with respect to~\(x\). We give the details in Remark~\ref{rem:diaz}. So the proof of Diaz is complete.

\emph{Constant coefficients.} Kalmes \cite[Theorem~2]{Kal21} proved for many operators and for arbitrary open sets that the condition in (a) is necessary. That it is sufficient was known if \(X\) and \(Y\) are \(P\)-convex for supports \cite[Theorem~1]{Kal21}. Debrouwere and Kalmes \cite[Theorem~3.10]{DK25} showed that for the operators in \eqref{e:semielliptic} with \(N=1\) it is enough to suppose this for \(X\). Cia\'s and Kalmes \cite[Theorems 33 and~39]{CK26} have results of this kind for larger classes of operators and for square systems. For closed sets and smooth Whitney jets they have a sufficient condition for operators with one characteristic direction \cite{CK26W}. A Runge theorem for overdetermined systems is due to Modica \cite{Mod80}. A set \(X\) is \(P\)-convex for supports if and only if the equation \(P(D)u=f\) has a solution \(u\in C^\infty(X)\) for every \(f\in C^\infty(X)\) \cite[Section~10.6]{HorII}. For the heat operator the two sets in \eqref{e:slit} do not have this property, because on a line \(t=c\ne0\) the distance to the complement is smaller at \(x=0\) than at \(x=\pm2\) \cite[Theorem~10.8.1]{HorII}. Theorem~\ref{thm:main} shows that for semi-elliptic operators with one characteristic direction no condition of this kind is needed. For other operators it can be necessary, see Remark~\ref{rem:other}.

\emph{Variable coefficients.} Colton \cite{Col75} approximates solutions in cylinders over plane domains by entire solutions, for equations of the second order with entire coefficients. Enciso, Garc\'ia-Ferrero and Peralta-Salas \cite[Theorem~1.1]{EGP19} approximate solutions of parabolic equations of the second order on closed sets by global solutions, for \(n\ge2\) and real coefficients that depend on \(t\) and \(x\). So for these equations the condition in (a) is sufficient if \(X=\RR\times\RR^n\), see also \cite[Section~1]{Kal21}. Shlapunov and Vilkov \cite{SV24} prove (a) for strongly parabolic systems whose solutions have the property of unique continuation with respect to~\(x\), with coefficients that depend on \(t\) and \(x\). Because of the doubt about the proof of Diaz they suppose that the slices \(X_t\) and \(Y_t\) are Lipschitz domains and that the lateral boundaries of \(X\) and \(Y\) are Lipschitz surfaces. For constant coefficients they also have a theorem for solutions in Sobolev spaces on domains with smooth boundaries \cite{SV25}. For equations with the principal part \(-a(t)\Delta\), where \(a\) is a real function, and with real coefficients of the first order the theorem follows from the one for the heat equation by a change of variables. For arbitrary open sets \(X\) and \(Y\) and coefficients that are not constant we do not know another result. For solutions of the heat equation near a compact set Gauthier and Tarkhanov have an approximation theorem with given poles \cite[Theorem~3.2]{GT08}.

\subsection{The ideas of the proofs}

By duality we have to show the following. Let \(\mu\) be a smooth function with compact support in \(\RR\times\RR^n\) such that \(P'\mu\) is a test function in \(Y\), where \(P'\) is the transposed operator, and suppose that all derivatives of \(\mu\) vanish at all points outside of \(Y\). Then \(\int P'\mu\cdot u\,dx\,dt=0\) for all solutions \(u\) in \(Y\) (Proposition~\ref{prop:dual}). If the support of \(\mu\) is contained in \(Y\), then this is an integration by parts. But points outside of \(Y\) can belong to the support of \(\mu\), and near them \(u\) need not be bounded. For the heat equation and the sets in \eqref{e:slit} an example is \(\mu=\chi\varphi\), where \(\chi\) is a test function that is \(1\) near \(\{0\}\times[-1,1]\), and \(\varphi\) is a solution of \(\partial_t\varphi+\partial_x^2\varphi=0\) of the kind found by Tychonoff, with \(\varphi(t,\cdot)=0\) for \(t\le0\) and \(\varphi(t,\cdot)\ne0\) for arbitrarily small \(t>0\).

\emph{Constant coefficients.} The idea is due to Diaz. Near such a point we cut \(\mu\) into pieces that live in products \([a,b]\times M\), where \(M\subset\RR^n\) is connected, all derivatives of \(\mu\) vanish at the times \(a\) and \(b\), and \((a,b)\times M\) is contained in \(Y\). We move the first half of such a piece a little forward in time and the second half a little backward. The new function has a compact support in \(Y\), so that an integration by parts is possible, and in the limit we see that the piece contributes nothing. Diaz uses the dilations \((t,x)\mapsto(r^2t,rx)\) with \(r\to1\) in place of the two translations. They map solutions of the heat equation to solutions. For operators with terms of lower order this is not so, but the translations with respect to \(t\) can always be used.

\emph{Coefficients that depend on the time.} First let \(N=1\). Now a translation does not map solutions to solutions. We consider the integrals \(\Phi(t)=\int\mu(t,x)u(t,x)\,dx\). Formally \(\Phi'(t)=-\int P'\mu\,u\,dx\), and since \(\Phi\) has a compact support, this gives the result. We have to show that a part of \(\Phi\) that belongs to a connected set of points \(x\) tends to \(0\) if \(t\) decreases to a time \(a\) at which \(\mu\) vanishes on this set. Let \(\Psi(s)=\int\mu(s,x)u(s+\delta,x)\,dx\) for \(s\ge a\) and a small \(\delta>0\). If the coefficients do not depend on \(t\), then the derivative of \(\Psi\) contains only terms from places where \(u\) is bounded, and we can let \(\delta\to0\). Otherwise it contains in addition an error of the size \(\delta\) with \(2b\) derivatives of \(\mu\). We repeat the argument for the error. After \(k\) steps on a time interval of the length \(h\) the error is at most \((C\delta hk^{2b-1})^k\) times the size of \(u(a+\delta,\cdot)\), because \(\mu\) is analytic in \(x\). With the best \(k\) the first factor is \(\exp(-c(\delta h)^{-1/(2b-1)})\). On the other hand, we show that \(u(a+\delta,\cdot)\) is at most of the size \(\exp(C\delta^{-1/(2b-1)})\). For small \(h\) the first number wins.

The bound for \(u\) is proved in Section~\ref{sec:growth}. It is a form of a known estimate in control theory. Let \(v\) be the solution of \(Pv=0\) for \(t>s\) with initial values in \(L^1(\RR^n)\) at the time \(s\), and let \(0<T\le1\). Then the norm of \(v(s+T,\cdot)\) in \(L^1(\RR^n)\) is at most \(C\exp(CT^{-1/(2b-1)})\) times the supremum over \(s<t<s+T\) of the norms of \(v(t,\cdot)\) in \(L^1\) of the set \(|x|>R\). This is a theorem of Bombach, Gabel, Seifert and Tautenhahn \cite[Theorem~4.8 and Remark~4.9]{BGST23}. They use the strategy of Lebeau and Robbiano in the form of Miller \cite{Mil10}. Lemma~\ref{lem:growth} can be deduced from it, if one applies it to the solution with the initial values \(w(s,\cdot)\) and lets \(s\) tend to~\(a\). We give a direct proof with entire functions.

If the coefficients are matrices, then the error in \(\Psi'\) still has the size \(\delta\). But when we repeat the argument, commutators with the coefficients appear, and the next steps do not give further factors \(\delta\). For systems we therefore change the comparison near the critical time (Section~\ref{sec:systems}). We do not move \(u\) in time, but apply the operators \(e^{-\eps p(D_x)}\) to it. For a fixed point \(x\) the result is, up to error terms, a solution of a hyperbolic system in the two variables \(\eps\) and \(t\), and so it is determined by the values of \(u\) at \(x\) and later times.

\medskip
This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. What is taken from the literature is credited at its place. The new results have not yet been reviewed and understood in full by a human reader.

\section{The part common to both cases}\label{sec:common}

\subsection{Solutions and dual solutions}

We write \(a\cdot b=\sum_ja_jb_j\) for \(a,b\in\CC^N\) and \(A^{\mathsf T}\) for the transposed matrix. The \emph{transposed operator} \(P'\) satisfies \(\int Pu\cdot\varphi\,dx\,dt=\int u\cdot P'\varphi\,dx\,dt\) if one of the two functions is a test function. In (A) it is \(P'(D)\) with \(P'(\zeta)=P(-\zeta)^{\mathsf T}\), and in (B) it is \(-\partial_t+Q(t,-D_x)^{\mathsf T}\). When we speak of all derivatives of a function, the function itself is one of them.

\begin{lemma}\label{lem:facts}
Let \(P\) be as in \textup{(A)} or \textup{(B)}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The matrix \(E(z;q)\) is a smooth function of \((z,q)\) for \(z\ne q\). We have \(PE(\,\cdot\,;q)=\delta_qI\) for all \(q\), and \(P'E(z;\,\cdot\,)^{\mathsf T}=\delta_zI\) for all \(z\).
\item Let \(\Omega\subseteq\RR\times\RR^n\) be open, \(w\in C^\infty(\Omega)^N\), and \(Pw=0\) or \(P'w=0\). Then for all \(t\in\RR\) and \(j\ge0\) the function \(\partial_t^jw(t,\cdot)\) is real analytic in \(\Omega_t\).
\item Let \(\nu\in C_c^\infty(\RR\times\RR^n)^N\), and suppose that \(\int\nu\cdot v\,dx\,dt=0\) for all solutions \(v\) in \(\RR\times\RR^n\). Then the function
\begin{equation}\label{e:mu}
\mu(q)=\int E(z;q)^{\mathsf T}\nu(z)\,dz\qquad(q\in\RR\times\RR^n)
\end{equation}
belongs to \(C_c^\infty(\RR\times\RR^n)^N\), and \(P'\mu=\nu\).
\end{enumerate}
\end{lemma}

The proof is in Lemma~\ref{lem:constfacts} for (A), in Lemma~\ref{lem:timefacts} for (B) with \(N=1\), and in Section~\ref{sec:systems} for (B) with \(N>1\). It follows from (a) with a cut-off function, as in the proof of Lemma~\ref{lem:timefacts}(b), that every distribution \(u\) with \(Pu=0\) is a smooth function. We get the same limits of solutions if we only ask for locally uniform convergence of the functions.

\subsection{The condition is sufficient: reduction to one function}

\begin{proposition}\label{prop:dual}
Let \(P\) be as in \textup{(A)} or \textup{(B)}, let \(Y\subseteq\RR\times\RR^n\) be open, and let \(\mu\in C_c^\infty(\RR\times\RR^n)^N\) be a function for which \(\nu=P'\mu\) has a compact support in \(Y\) and all derivatives of \(\mu\) vanish at all points outside of \(Y\). Then \(\int\nu\cdot u\,dx\,dt=0\) for all solutions \(u\) in \(Y\).
\end{proposition}

This is proved in Section~\ref{ssec:constdual} for (A) and in Sections~\ref{sec:sufficient} and~\ref{sec:systems} for (B). In the proofs we use the following property of \(\mu\). Let \(K=\supp\nu\), and let \(\cZ\) be the set of all points outside of \(K\) at which all derivatives of \(\mu\) vanish.

\begin{lemma}\label{lem:zeros}
Let \(M\subseteq\RR^n\) be connected, and suppose that \(\{t\}\times M\) does not meet \(K\). Then either \(\{t\}\times M\subseteq\cZ\) or \((\{t\}\times M)\cap\cZ=\varnothing\).
\end{lemma}

\begin{proof}
Let \(G\) be the connected component of \(\RR^n\setminus K_t\) that contains \(M\). Outside of \(K\) we have \(P'\mu=0\). So by Lemma~\ref{lem:facts}(b) the functions \(\partial_t^j\mu(t,\cdot)\) are real analytic in \(G\). If all their derivatives vanish at one point of \(G\), then they vanish in \(G\).
\end{proof}

\begin{proof}[Proof that the condition in Theorem~\textup{\ref{thm:main}} is sufficient]
Let \(S\) satisfy the condition in (b), let \(\Lambda\) be a continuous linear form on \(C^\infty(Y)^N\) that vanishes on all functions \eqref{e:poles}, and let \(u\) be a solution in \(Y\). By the theorem of Hahn and Banach we have to show that \(\Lambda(u)=0\). Let \(\varphi\in C_c^\infty(Y)\) be \(1\) near \(\supp\Lambda\). For every solution \(v\) in \(Y\) we have \(v(z)=\int E(z;q)\,P(\varphi v)(q)\,dq\) near \(\supp\Lambda\), and \(P(\varphi v)=0\) there. Since \(E(z;q)\) is smooth for \(z\ne q\), a partial integration gives \(\Lambda(v)=\int\nu\cdot v\,dx\,dt\) with a function \(\nu\in C_c^\infty(Y)^N\) that does not depend on \(v\). In particular \(\int\nu\cdot v\,dx\,dt=0\) for all functions \eqref{e:poles}. Let \(\mu\) be the function in Lemma~\ref{lem:facts}(c), and let \(K\) and \(\cZ\) be as above. We show that all points outside of \(Y\) belong to \(\cZ\). Then Proposition~\ref{prop:dual} gives \(\Lambda(u)=0\).

Let \((t,x)\notin Y\), and let \(C\) be the connected component of \(\RR^n\setminus Y_t\) that contains \(x\). Since \(K\subset Y\), the set \(\{t\}\times C\) does not meet \(K\). By Lemma~\ref{lem:zeros} it is enough to find a point of \(\cZ\) in \(\{t\}\times C\). If \(C\) is not bounded, there is such a point, because the support of \(\mu\) is compact. Let \(C\) be bounded. Then \(C\) is compact. By hypothesis \(\{t\}\times C\) contains a point \(q\) with \(q\notin X\) or \(q\in\overline S\). If \(q\notin X\) or \(q\in S\), then the functions \(\partial_q^\alpha E(\,\cdot\,;q)a\) with \(a\in\CC^N\) are of the form \eqref{e:poles}, and by \eqref{e:mu} \(a\cdot\partial^\alpha\mu(q)=\int\nu(z)\cdot\partial_q^\alpha E(z;q)a\,dz=0\) for all \(\alpha\). By continuity all derivatives of \(\mu\) also vanish at the other points of \(\overline S\), and these points do not belong to \(Y\). So in all cases \(q\in\cZ\).
\end{proof}

\subsection{The condition is necessary: a cut-off function}

\begin{lemma}\label{lem:cutoff}
Let \(S\) be as in Theorem~\textup{\ref{thm:main}(b)}, and let \(C_0\) be a compact connected component of \(\RR^n\setminus Y_{t_0}\) that is contained in \(X_{t_0}\) and for which \(\{t_0\}\times C_0\) does not contain a point of \(\overline S\). There are a \(\chi\in C_c^\infty(\RR^n)\) that is \(1\) near \(C_0\) and an \(\eps>0\) with
\[
[t_0-\eps,t_0+\eps]\times\supp\chi\subset X\setminus\overline S,\qquad[t_0-\eps,t_0+\eps]\times\supp d\chi\subset Y .
\]
\end{lemma}

\begin{proof}
Let \(A=\RR^n\setminus Y_{t_0}\), and let \(V\) be a bounded open set with \(C_0\subset V\) and \(\overline V\subset X_{t_0}\) for which \(\{t_0\}\times\overline V\) does not meet \(\overline S\). In the compact set \(A\cap\overline V\) the set \(C_0\) is a connected component, and so it is the intersection of all subsets of \(A\cap\overline V\) that contain it and are open and closed in \(A\cap\overline V\). By compactness one of these sets, \(A_1\), is contained in \(V\). Then \(A_1\) and \(A\setminus A_1\) are closed, and there is a \(\chi\in C_c^\infty(V)\) that is \(1\) near \(A_1\) and \(0\) near \(A\setminus A_1\). The support of \(d\chi\) is a compact subset of \(Y_{t_0}\). So the inclusions are true for small \(\eps\).
\end{proof}

\section{Constant coefficients}\label{sec:constant}

In this section \(P=P(D)\) is as in (A).

\subsection{Fundamental solutions and dual solutions}

\begin{lemma}\label{lem:constfacts}
There is an \(N\times N\) matrix \(E\) of distributions in \(\RR\times\RR^n\) that is smooth outside of the origin and satisfies \(P(D)E=\delta I\) and \(E\,P(D)=\delta I\). In the second equation the operator acts from the right, that is, \(E\,P(D)=\sum_\beta D^\beta E\,A_\beta\) if \(P(D)=\sum_\beta A_\beta D^\beta\). With \(E(z;q)=E(z-q)\) Lemma~\textup{\ref{lem:facts}} is true.
\end{lemma}

\begin{proof}
Let \(\Pad\) be the adjugate of the matrix \(P\), so that \(P\,\Pad=\Pad P=p\,I\). By \cite[Theorems 11.1.1 and 11.1.11]{HorII} the operator \(p(D)\) is hypoelliptic, and it has a fundamental solution \(F\) that is smooth outside of the origin. The matrix \(E=\Pad(D)F\) has the properties in the first two sentences. This gives Lemma~\ref{lem:facts}(a), because \(P'E(z;\,\cdot\,)^{\mathsf T}\) is the transposed matrix of \((E\,P(D))(z-\,\cdot\,)\).

(b) If \(P(D)w=0\), then \(p(D)w=\Pad(D)P(D)w=0\). In the same way \(P'(D)w=0\) implies \(p(-D)w=0\). So each component of \(w\) is a solution of a semi-elliptic equation with the exponents \(m_0\) and \(m\) in \eqref{e:semielliptic}. On compact subsets of \(\Omega\) it satisfies \(|D_t^jD_x^\alpha w|\le C^{j+|\alpha|+1}j^{jm/m_0}|\alpha|^{|\alpha|}\) for all \(j\) and \(\alpha\) \cite[Theorem~11.4.12 and Example~11.4.15]{HorII}. This proves Lemma~\ref{lem:facts}(b).

(c) Let \(w\in C^\infty(\RR\times\RR^n)^N\) and \(p(D)w=0\). Then \(\Pad(D)w\) is a solution in \(\RR\times\RR^n\), and so \(\int\nu'\cdot w\,dx\,dt=\int\nu\cdot\Pad(D)w\,dx\,dt=0\) with \(\nu'=(\Pad)'(D)\nu\) and \((\Pad)'(\zeta)=\Pad(-\zeta)^{\mathsf T}\). So every component of \(\nu'\) is orthogonal to all smooth solutions of \(p(D)w=0\) in \(\RR\times\RR^n\). By \cite[Lemma~7.3.7 and Theorem~7.3.2]{HorI} there is a \(\mu\) with compact support and \(p(-D)\mu=\nu'\). It is smooth, because \(p(-D)\) is hypoelliptic. Since \(P'(D)(\Pad)'(D)=p(-D)\), we have
\[
p(-D)\bigl(P'(D)\mu-\nu\bigr)=P'(D)\nu'-p(-D)\nu=0 .
\]
A distribution with compact support that is annihilated by \(p(-D)\) is \(0\). So \(P'(D)\mu=\nu\). Now \eqref{e:mu} follows from \(P(D)E=\delta I\) by an integration by parts.
\end{proof}

\subsection{The condition is necessary}

\begin{lemma}\label{lem:thin}
For every \(\eps>0\) there is a function \(\varphi_0\in C^\infty(\RR\times\RR^n)^N\) with \(P'(D)\varphi_0=0\) that vanishes for \(|t|\ge\eps\) and for which \(\varphi_0(0,\cdot)\) is not the zero function.
\end{lemma}

\begin{proof}
For the heat equation this is Tychonoff's example \cite{Tyc35}, and for scalar operators see \cite[Theorem~5]{Kal21}. We look for a function of \(t\) and \(x_1\). For \(\tau\in\CC\) let \(q_\tau(\xi_1)=p(-\tau,-\xi_1,0,\dots,0)\), and let \(U(\tau,\cdot)\) be the solution of the ordinary differential equation
\[
q_\tau(D_1)U=0,\qquad D_1^kU(\tau,0)=0\quad(0\le k<m-1),\qquad D_1^{m-1}U(\tau,0)=1 .
\]
By \eqref{e:semielliptic} the coefficient of \(D_1^m\) is a constant different from \(0\), and the coefficient of \(D_1^k\) is a polynomial in \(\tau\) of degree at most \(m_0(1-k/m)\). Let \(\lambda=(1+|\tau|)^{m_0/m}\). If we write the equation as a system of the first order for the functions \(\lambda^{-k}D_1^kU\), \(k<m\), then its matrix has a norm of at most \(C\lambda\). So for every \(k\) we have \(|D_1^kU(\tau,x_1)|\le C_k\lambda^k\exp(C\lambda|x_1|)\). Let
\[
W(\tau,x_1)=(\Pad)'(\tau,D_1,0,\dots,0)\,U(\tau,x_1) .
\]
This is an \(N\times N\) matrix of functions, and \(P'(\tau,D_1,0,\dots,0)W=q_\tau(D_1)U\,I=0\).

For no \(\tau\) is \(W(\tau,\cdot)\) the zero matrix. To see this we note that the derivatives \(D_1^kU(\tau,\cdot)\), \(k<m\), form a basis of the solutions of \(q_\tau(D_1)w=0\). If \(W(\tau,\cdot)=0\), then the entries of \((\Pad)'(\tau,D_1,0,\dots,0)\) annihilate all these solutions, and so they are divisible by \(q_\tau\). Since \(P'(\tau,\xi_1,0,\dots,0)\,(\Pad)'(\tau,\xi_1,0,\dots,0)=q_\tau(\xi_1)\,I\), the matrix \(P'(\tau,\xi_1,0,\dots,0)\) would have an inverse whose entries are polynomials in \(\xi_1\). But its determinant \(q_\tau(\xi_1)\) has the degree \(m\ge1\).

Let \(1<\sigma<m/m_0\). There is a \(g\ne0\) in \(C_c^\infty((-\eps/2,\eps/2))\) in the Gevrey class of order \(\sigma\). Its Fourier transform satisfies \(|\hat g(\tau)|\le C_ge^{-c_g|\tau|^{1/\sigma}}\) for real \(\tau\), with positive numbers \(C_g\) and \(c_g\). Since \(1/\sigma>m_0/m\), the integral
\[
\varphi_1(t,x)=\frac1{2\pi}\int_{\RR}e^{it\tau}\,\hat g(\tau)\,W(\tau,x_1)\,d\tau
\]
converges with all derivatives. It defines a smooth function with \(P'(D)\varphi_1=0\), and it is not \(0\), because \(\hat g(\tau)W(\tau,\cdot)\ne0\) for almost all real~\(\tau\). For fixed \(x_1\) the entire function \(W(\cdot,x_1)\) has an order of at most \(m_0/m<1\). So for every \(\kappa>0\) the function \(|\hat g(\tau)W(\tau,x_1)|\) is at most \(C_\kappa\exp(h(\operatorname{Im}\tau)+\kappa|\tau|)\), where \(h(r)\) is the largest value of \(rt\) for \(t\in\supp g\). Hence by the theorem of Paley and Wiener \(\varphi_1(\cdot,x)\) vanishes outside of the smallest interval that contains the support of \(g\). We choose a time \(t_1\) and a column of \(\varphi_1\) that is not the zero function at the time \(t_1\), and take this column of \(\varphi_1(t+t_1,x)\) for \(\varphi_0(t,x)\). Since \(|t_1|<\eps/2\), it vanishes for \(|t|\ge\eps\).
\end{proof}

Let \(S\), \(C_0\), \(t_0\), \(\chi\) and \(\eps\) be as in Lemma~\ref{lem:cutoff}. We show that there is a solution in \(Y\) that is not a limit of functions~\eqref{e:poles}. The proof is the one of Jones \cite[p.~291]{Jon75} and Diaz \cite[Section~4]{Dia80}, with a derivative of \(E\) as in \cite[proof of Theorem~2]{Kal21}. We may assume that \(t_0=0\).

Let \(\varphi_0\) be as in Lemma~\ref{lem:thin} for this \(\eps\), and let \(\varphi(t,x)=\chi(x)\varphi_0(t,x)\). Then \(\varphi\in C_c^\infty(X)^N\), and the support of \(P'(D)\varphi\) is a compact subset of \(Y\), because \(P'(D)\varphi=0\) where \(\chi\) is constant. If \(v\) is a solution in \(X\), then \(\int v\cdot P'(D)\varphi\,dx\,dt=\int P(D)v\cdot\varphi\,dx\,dt=0\). The same is true for \(v=\partial_q^\alpha E(\,\cdot\,;q)c\) with \(q\in S\) and \(c\in\CC^N\), because \(\varphi\) vanishes near \(q\). By continuity it is true for all limits of functions~\eqref{e:poles}. Now let \(x_0\in C_0\). By Lemma~\ref{lem:facts}(b) the function \(\varphi_0(0,\cdot)\) is real analytic, and it is not \(0\). So there are a derivative \(\partial_x^\alpha\) and an \(a\in\CC^N\) with \(a\cdot\partial_x^\alpha\varphi_0(0,x_0)\ne0\). Since \((0,x_0)\notin Y\), the function \(u=\partial_x^\alpha E(\,\cdot\,-(0,x_0))a\) is a solution in \(Y\). But
\[
\int u\cdot P'(D)\varphi\,dx\,dt=(-1)^{|\alpha|}a\cdot\partial_x^\alpha\varphi(0,x_0)=(-1)^{|\alpha|}a\cdot\partial_x^\alpha\varphi_0(0,x_0)\ne0 .
\]
So \(u\) is not a limit of functions~\eqref{e:poles}.

\subsection{Proof of Proposition~\ref{prop:dual}}\label{ssec:constdual}

For the systems \eqref{e:system} the proof in Section~\ref{sec:sufficient} is also valid. There Lemma~\ref{lem:flat} follows without an estimate for the growth of \(u\), because there is no sum in \eqref{e:derivative}. The following proof is valid for all operators in (A), also for those of higher order in \(t\).

Let \(\Gamma=\supp\mu\setminus Y\). This is a compact set. If it is empty, then \(\int\nu\cdot u\,dx\,dt=\int\mu\cdot P(D)u\,dx\,dt=0\), and there is nothing more to prove. By hypothesis the set \(\Gamma\) is contained in \(\cZ\), and so it does not meet \(K\).

Let \(h>0\) be small. We take the grid of the closed cubes with the side \(h\) and with vertices in \((h\mathbb Z)^{1+n}\), and we let \(F\) be the union of all cubes of the grid that contain a point whose distance from \(\Gamma\) is at most \(h\). This is a compact neighbourhood of \(\Gamma\), and \(F\cap K=\varnothing\) if \(h\) is small enough. Let \(t_l=lh\) for \(l\in\mathbb Z\). The part of \(F\) that consists of cubes between the times \(t_{l-1}\) and \(t_l\) is \([t_{l-1},t_l]\times R_l\) with a finite union \(R_l\) of cubes in \(\RR^n\). Let \(M_{l,1},M_{l,2},\dots\) be the connected components of \(R_l\). There are finitely many of them, and they have positive distances from each other. So \(F\) is the union of the finitely many sets \([t_{l-1},t_l]\times M_{l,i}\).

The sets \(\{t_l\}\times(M_{l,i}\cap M_{l+1,j})\) have only finitely many connected components, and these are compact. Let \(\Sigma\) be the union of those that do not meet \(\Gamma\). We choose a \(\varphi\in C_c^\infty(\RR\times\RR^n)\) whose support is contained in the interior of \(F\), with \(\varphi=1\) near \(\Gamma\) and \(\varphi=0\) near \(\Sigma\). Then the support of \((1-\varphi)\mu\) is a compact subset of \(Y\). Near \(\Gamma\) we have \(P'(D)(\varphi\mu)=P'(D)\mu=0\), so that the support of \(P'(D)(\varphi\mu)\) is a compact subset of \(Y\) too. Hence
\[
\int\nu\cdot u\,dx\,dt=\int P'(D)\bigl((1-\varphi)\mu\bigr)\cdot u\,dx\,dt+\int P'(D)(\varphi\mu)\cdot u\,dx\,dt=\int P'(D)(\varphi\mu)\cdot u\,dx\,dt .
\]

We fix one of the sets \([t_{l-1},t_l]\times M\), \(M=M_{l,i}\). Let \(T\) be the set of all \(t\in[t_{l-1},t_l]\) with \(\{t\}\times M\subseteq\cZ\). This is a closed set, and \(P'(D)(\varphi\mu)=0\) on \(T\times M\). If \(t\in[t_{l-1},t_l]\) does not belong to \(T\), then by Lemma~\ref{lem:zeros} the set \(\{t\}\times M\) does not meet \(\cZ\), and it is contained in \(Y\). Therefore \(\int\nu\cdot u\,dx\,dt\) is the absolutely convergent sum of the integrals
\begin{equation}\label{e:piece}
\int_J\int_MP'(D)(\varphi\mu)\cdot u\,dx\,dt
\end{equation}
over all our sets \([t_{l-1},t_l]\times M\) and all connected components \(J\) of \([t_{l-1},t_l]\setminus T\). We show that all these integrals are~\(0\).

Let \(a<b\) be the end points of \(J\). \emph{All derivatives of \(\varphi\mu\) vanish at the boundary points of \([a,b]\times M\).} To see this let \((t,x)\) be such a point. First we note that \(\varphi=0\) near \((t,x)\) if \((t,x)\) is not an interior point of \(F\). This is the case if \(x\) is a boundary point of \(M\), because then there are points \((t',x')\) with \(t_{l-1}<t'<t_l\) and \(x'\notin R_l\) arbitrarily near to \((t,x)\), and they do not belong to \(F\). Now let \(x\) be an interior point of \(M\), so that \(t=a\) or \(t=b\). If \(t\in T\), then \((t,x)\in\cZ\), and all derivatives of \(\mu\) vanish at \((t,x)\). If \(t\notin T\), then \(t\) is one of the times \(t_{l-1}\) and \(t_l\), and \(\{t\}\times M\) does not meet \(\cZ\), so that it does not meet \(\Gamma\) either. If \((t,x)\) is an interior point of \(F\), then \(x\) also belongs to a connected component \(M'\) of \(R_{l-1}\) or \(R_{l+1}\), and the connected component of \(\{t\}\times(M\cap M')\) that contains \((t,x)\) does not meet \(\Gamma\). So \((t,x)\in\Sigma\), and \(\varphi=0\) near \((t,x)\).

So the function \(g\) that is equal to \(\varphi\mu\) in \([a,b]\times M\) and \(0\) at all other points belongs to \(C_c^\infty(\RR\times\RR^n)^N\), and the support of \(P'(D)g\) is a compact subset of \(Y\). We choose \(\delta\) with \(0<2\delta<b-a\) and \(\theta\in C^\infty(\RR)\) with \(\theta(t)=1\) for \(t\le a+\delta\) and \(\theta(t)=0\) for \(t\ge b-\delta\). For \(0<\eps<\delta\) let
\[
g_\eps(t,x)=\theta(t)\,g(t-\eps,x)+(1-\theta(t))\,g(t+\eps,x) .
\]
The support of \(g_\eps\) is contained in \([a+\eps,b-\eps]\times M\), and this is a compact subset of \(Y\). So
\begin{equation}\label{e:geps}
\int P'(D)g_\eps\cdot u\,dx\,dt=\int g_\eps\cdot P(D)u\,dx\,dt=0 .
\end{equation}
The coefficients of \(P'(D)\) do not depend on \(t\). By the rule of Leibniz there are differential operators \(P_1,P_2,\dots\) with constant coefficients such that
\begin{align*}
P'(D)g_\eps(t,x)={}&\theta(t)\,(P'(D)g)(t-\eps,x)+(1-\theta(t))\,(P'(D)g)(t+\eps,x)\\
&+\sum_{k\ge1}\theta^{(k)}(t)\bigl(P_kg(t-\eps,x)-P_kg(t+\eps,x)\bigr) .
\end{align*}
Now let \(\eps\to0\). The first two terms converge uniformly to \(\theta P'(D)g+(1-\theta)P'(D)g=P'(D)g\), and for small \(\eps\) their supports are contained in a fixed compact subset of \(Y\). The sum converges uniformly to \(0\), and its support is contained in the compact subset \([a+\delta,b-\delta]\times M\) of \(Y\). Since \(u\) is bounded on compact subsets of \(Y\), \eqref{e:geps} gives \(\int P'(D)g\cdot u\,dx\,dt=0\). This is the integral \eqref{e:piece}. So \(\int\nu\cdot u\,dx\,dt=0\). \qed

\subsection{Remarks}

\begin{remark}\label{rem:diaz}
Here are the details on the step in the proof of Diaz \cite[p.~645, line~19]{Dia80} that is not accepted in \cite[Section~5]{GT08}. In our notation Diaz covers a neighbourhood of \(\Gamma\) by the closures of finitely many disjoint connected open sets \(D_i=J_i\times B_i\), where \(J_i\) is an interval and \(B_i\subset\RR^n\). These closures do not meet~\(K\). (Such sets exist. One divides the time into short intervals \(J\). For each of them one covers the points \(x\) with \((\overline J\times\{x\})\cap\Gamma\ne\varnothing\) by finitely many small open cubes, no two of which have faces in the same hyperplane, and one takes the products of \(J\) with the connected components of the union of these cubes.) The proof uses that every connected component of \(D_i\setminus\cZ\) is a product of an interval and an open set. To see this let \(t\in J_i\). Since \(B_i\) is connected, \(\{t\}\times B_i\) is either contained in \(\cZ\) or disjoint from \(\cZ\), by Lemma~\ref{lem:zeros}. So \(D_i\setminus\cZ=(J_i\setminus T_i)\times B_i\) with a set \(T_i\) that is closed in \(J_i\), and the connected components are the products of \(B_i\) with the connected components of \(J_i\setminus T_i\).
\end{remark}

\begin{remark}\label{rem:larger}
The condition \eqref{e:semielliptic} can be weakened. In the proof that the condition in Theorem~\ref{thm:main} is sufficient we use only that \(p(D)\) is hypoelliptic, that its solutions are real analytic with respect to \(x\), and that the coefficients do not depend on~\(t\). If \(p\) is hypoelliptic, then the solutions are real analytic with respect to \(x\) if there is a number \(C\) such that \(|\xi|\le C(1+|\operatorname{Im}\tau|+|\operatorname{Im}\xi|)\) for all zeros \((\tau,\xi)\in\CC\times\CC^n\) of \(p\) \cite[Theorems 11.4.8 and~11.4.12]{HorII}. In this case the condition in Theorem~\ref{thm:main} is sufficient. It is not always necessary, as one sees from elliptic operators. But apart from the properties just named we use \eqref{e:semielliptic} in the proof of the necessity only for Lemma~\ref{lem:thin}, and there it is enough that \(p(\tau,\xi)-p_m(\xi)\) has a degree less than \(m\), where \(p_m\) is a form of degree \(m\) with \(p_m(\xi)\ne0\) for \(\xi\in\RR^n\setminus\{0\}\). (For \(N=1\) it is even enough that a factor of \(p\) has this property, because a function \(\varphi_0\) for the factor can also be used for~\(p\).) Then we replace the number \(m_0/m\) in the proof by the largest of the numbers \(j/(m-k)\) for the monomials \(\tau^j\xi_1^k\), \(k<m\), of the polynomial \(p(\tau,\xi_1,0,\dots,0)\), and this is less than~\(1\). (For \(N=1\) it is contained in \cite[Theorem~2]{Kal21} that the condition is necessary for these operators.) So Theorem~\ref{thm:main} is also true for products of operators of the form \eqref{e:semielliptic} with different numbers \(m_0/m\), for example for \((\partial_t-\Delta)(\partial_t+\Delta^2)\), which is not semi-elliptic, and it is true for \((\partial_t-\Delta)(\partial_t^2+\Delta)\), where the second factor is elliptic.
\end{remark}

\begin{remark}\label{rem:other}
For operators that are not hypoelliptic the condition in Theorem~\ref{thm:main}(a) is in general not sufficient without a condition on \(X\) as in \cite[Theorem~3.3]{DK25}. Let \(P(D)=\partial_1\) in \(\RR^2\). Here the lines \(x_2=\mathrm{const}\) take the place of the slices. Let \(X\) be the plane without the segments \(\{0\}\times[-1,0]\) and \(\{1\}\times[0,1]\), and let \(Y=X\setminus([0,1]\times\{0\})\). For no line \(H\) of this kind is a compact connected component of \(H\setminus Y\) contained in \(X\). If \(v\in C^\infty(X)\) and \(\partial_1v=0\), then \(v(-1,0)=v(\frac12,0)=v(2,0)\), as one sees on the lines just above and just below the line \(x_2=0\). Let \(\theta\in C_c^\infty((-1,1))\) with \(\theta(0)=1\). For \(x\in Y\) let \(u(x)=\theta(x_2)\) if \(Y\) contains all points \((s,x_2)\) with \(s\le x_1\), and let \(u(x)=0\) otherwise. Then \(u\in C^\infty(Y)\) and \(\partial_1u=0\), but \(u(-1,0)=1\) and \(u(2,0)=0\). So \(u\) is not a limit of solutions in~\(X\).
\end{remark}

\section{Coefficients that depend on the time: one equation}\label{sec:time}

In this section \(P\) is as in (B) with \(N=1\).

\subsection{Fundamental solutions and dual solutions}

We write \(\gamma=1/(2b-1)\). The letters \(c\) and \(C\) stand for positive numbers that can change from line to line. If nothing else is said, then they depend only on \(P\), on a compact interval \(J\) that contains all times in question, and on the bounded set of the points \(x\) in question.

\begin{lemma}\label{lem:symbol}
There is an \(\eps_0\in(0,\frac\pi{8b})\) with the following property. Let \(\theta\in\RR^n\) with \(|\theta|=1\), let \(\xi_0\in\RR^n\), \(z\in\CC\) and \(s,t\in J\). Let \(\kappa=1\) if \(t\ge s\) and \(\kappa=-1\) if \(t\le s\), and suppose that \(z^{2b}=\kappa|z|^{2b}e^{i\psi}\) with \(|\psi|\le2b\eps_0\). Then \(|U(t,s,z\theta)|\le C\,e^{-c|t-s||z|^{2b}}\) and \(|U(t,s,\xi_0+z\theta)|\le C(\xi_0)\,e^{-c|t-s||z|^{2b}}\).
\end{lemma}

\begin{proof}
By \eqref{e:parabolic} and by compactness there is a \(c>0\) with \(\re(e^{i\psi}Q_{2b}(r,\theta))\ge2c\) for \(r\in J\), \(|\theta|=1\) and \(|\psi|\le2b\eps_0\), if \(\eps_0\) is small. So \(\kappa\re Q(r,\xi_0+z\theta)\ge2c|z|^{2b}-C(\xi_0)(1+|z|^{2b-1})\ge c|z|^{2b}-C'(\xi_0)\). The logarithm of \(|U|\) is minus the integral of \(\re Q\) from \(s\) to~\(t\).
\end{proof}

The directions \(\arg z=j\pi/(2b)\) with even \(j\) are the good ones for \(t\ge s\), and those with odd \(j\) are the good ones for \(t\le s\). Between the corresponding sectors \(|\arg z-j\pi/(2b)|\le\eps_0\) there are \(4b\) sectors with the opening \(\frac\pi{2b}-2\eps_0\), which is smaller than \(\frac\pi{2b}\).

\begin{lemma}\label{lem:timefacts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function \(E(z;q)\) of \((z,q)\) is smooth for \(z\ne q\). We have \(PE(\,\cdot\,;q)=\delta_q\) and \(P'E(z;\,\cdot\,)=\delta_z\), where \(P'=-\partial_s+Q(s,-D_y)\) acts on the variables \(q=(s,y)\). The integral of \(|E(t,x;s,y)|\) over \(x\in\RR^n\) is at most \(C\) for \(s,t\in J\).
\item Let \(\Omega\subseteq\RR\times\RR^n\) be open, let \(w\in C^\infty(\Omega)\) with \(Pw=0\) or \(P'w=0\), and let \(\Omega_0\subset\Omega\) be compact. There is a number \(C\) with
\begin{equation}\label{e:analytic}
|\partial_x^\alpha w|\le C^{|\alpha|+1}\,|\alpha|!\quad\text{on }\Omega_0\text{ for all }\alpha\in\ZZ_{\ge0}^n .
\end{equation}
\item Let \(\nu\in C_c^\infty(\RR\times\RR^n)\), and suppose that \(\int\nu v\,dx\,dt=0\) for all solutions \(v\) in \(\RR\times\RR^n\). Then the function \(\mu\) in \eqref{e:mu} belongs to \(C_c^\infty(\RR\times\RR^n)\), and \(P'\mu=\nu\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For real \(\xi\) and \(\eta\) we have \(\re Q(r,\xi+i\eta)\ge c|\xi|^{2b}-C|\eta|^{2b}-C\). In \eqref{e:fundamental} we can replace \(\xi\) by \(\xi+i\eta\). For \(x\in\CC^n\) let \(x'=\re x-y\) and \(\eta=c'(|x'|/(t-s))^\gamma x'/|x'|\) with a small \(c'\). We get for \(s<t\) in \(J\) and all \(\alpha\)
\begin{equation}\label{e:kernelbound}
|\partial_x^\alpha E(t,x;s,y)|\le C_\alpha\,(t-s)^{-\frac{n+|\alpha|}{2b}}\exp\Bigl(-c\Bigl(\frac{|x'|^{2b}}{t-s}\Bigr)^\gamma+C\Bigl(\frac{|\im x|^{2b}}{t-s}\Bigr)^\gamma\Bigr) ,
\end{equation}
because \(|\langle\im x,\xi\rangle|\le\frac c2(t-s)|\xi|^{2b}+C(|\im x|^{2b}/(t-s))^\gamma\). The derivatives with respect to \(t\) and \(s\) can be expressed by derivatives with respect to \(x\) for \(t>s\). So \(E\) is smooth outside of the set where \((t,x)=(s,y)\). For \(t>s\) we have \(PE=0\) and \(P'E=0\). For \(t-s\to0\) the function \(E(t,\,\cdot\,;s,y)\) converges to \(\delta_y\). This gives the equations. The last statement follows from \eqref{e:kernelbound}.

(b) Let \(\varphi\in C_c^\infty(\Omega)\) be \(1\) near \(\Omega_0\). If \(Pw=0\), then \(w(z)=\int E(z;q)\,P(\varphi w)(q)\,dq\) for \(z\in\Omega_0\) by (a), and \(P(\varphi w)=0\) near \(\Omega_0\). By \eqref{e:kernelbound} \(E(t,x;s,y)\) is for \((s,y)\in\supp P(\varphi w)\) and real \((t,x)\in\Omega_0\) a bounded holomorphic function of \(x\) in a complex neighbourhood whose size does not depend on the points. So \eqref{e:analytic} follows from Cauchy's estimates. The case \(P'w=0\) is the same with the variables exchanged. By the equation the derivatives of \(w\) with respect to \(t\) can be expressed by derivatives with respect to \(x\), and the coefficients do not depend on \(x\). So all \(\partial_t^jw(t,\cdot)\) are real analytic, as Lemma~\ref{lem:facts}(b) says.

(c) By (a) \(P'\mu=\nu\), and \(\mu\) is smooth. We have \(\mu(s,\cdot)=0\) if \(s\) is larger than all times in \(\supp\nu\). Let \(\nu(t,x)=0\) for \(|x|>R\), and let \(\hat\nu(t,\zeta)=\int e^{i\langle x,\zeta\rangle}\nu(t,x)\,dx\). For \(\zeta\in\CC^n\) the function \(v(t,x)=e^{i\langle x,\zeta\rangle}U(t,0,\zeta)\) is a solution in \(\RR\times\RR^n\). So
\begin{equation}\label{e:twointegrals}
\int e^{i\langle y,\zeta\rangle}\mu(s,y)\,dy=\int_s^\infty U(t,s,\zeta)\,\hat\nu(t,\zeta)\,dt=-\int_{-\infty}^sU(t,s,\zeta)\,\hat\nu(t,\zeta)\,dt .
\end{equation}
Hence \(\mu(s,\cdot)=0\) if \(s\) is smaller than all times in \(\supp\nu\). Let \(h(\zeta)\) be the function \eqref{e:twointegrals} for a fixed \(s\). It is entire, and for real \(\zeta\) we have \(|h(\zeta)|\le C_0\). Let \(\xi_0,\theta\in\RR^n\) with \(|\theta|=1\), and consider \(h(\xi_0+z\theta)\) as a function of \(z\in\CC\). We have \(|\hat\nu(t,\xi_0+z\theta)|\le Ce^{R|\im z|}\). By Lemma~\ref{lem:symbol} and the first or the second integral in \eqref{e:twointegrals} \(|h(\xi_0+z\theta)|\le C(\xi_0)e^{R|z|}\) in the sectors \(|\arg z-j\pi/(2b)|\le\eps_0\). In the other sectors, whose opening is smaller than \(\frac\pi{2b}\), \(h\) is at most \(C\exp(C|z|^{2b})\). By the Phragm\'en--Lindel\"of principle \(h(\xi_0+z\theta)\) is of exponential type. It is bounded by \(C_0\) for real \(z\), and for \(z=\pm i\varrho\), \(\varrho>0\), it is at most \(C(\xi_0)e^{R\varrho}\), because these directions belong to our sectors. Again by the Phragm\'en--Lindel\"of principle, now in the four quadrants for \(h(\xi_0+z\theta)e^{\pm iRz}\) and then in the half-planes, \(|h(\xi_0+z\theta)|\le C_0e^{R|\im z|}\). For \(z=i\varrho\) this is \(|h(\xi_0+i\eta)|\le C_0e^{R|\eta|}\) for all \(\xi_0,\eta\in\RR^n\). By the theorem of Paley, Wiener and Schwartz \(\mu(s,y)=0\) for \(|y|>R\).
\end{proof}

\subsection{The growth of solutions with compact support in space}\label{sec:growth}

\begin{lemma}\label{lem:growth}
Let \(R>0\). There is a number \(C\) such that the following is true for all \(a<a_1\) in \(J\) with \(a_1-a\le1\). Let \(w\in C^\infty((a,a_1]\times\RR^n)\) with \(w(t,x)=0\) for \(|x|\ge R\), and let
\begin{equation}\label{e:rightside}
\int_{\RR^n}|\partial_x^\alpha Pw(t,x)|\,dx\le1\qquad(a<t\le a_1,\ |\alpha|\le n+1) .
\end{equation}
Then
\[
\int_{\RR^n}|w(t,x)|\,dx\le\exp\bigl(C(t-a)^{-\gamma}\bigr)\qquad(a<t\le a_1) .
\]
\end{lemma}

Nothing is supposed about \(w\) for \(t\to a\) and about \(w(a_1,\cdot)\). The important hypothesis is that \(w(t,\cdot)\) has a compact support. The exponent \(\gamma\) cannot be smaller. For \(P=\partial_t+(-\Delta)^b\) an example is \(w(t,x)=\chi(x)E(t,x+iy;a,0)\), where \(\chi\) is a test function that is \(1\) near \(0\), and \(y\in\RR^n\setminus\{0\}\) is small. By \eqref{e:kernelbound} \(Pw\) is bounded, and \(w(t,0)=(2\pi)^{-n}\int e^{-\langle y,\xi\rangle-(t-a)|\xi|^{2b}}\,d\xi\) grows like \(\exp(c(t-a)^{-\gamma})\).

\begin{proof}
Let \(f=Pw\), \(\hat w(t,\zeta)=\int e^{-i\langle x,\zeta\rangle}w(t,x)\,dx\), and \(\hat f\) in the same way. Let \(m(t)=\int|w(t,x)|\,dx\). For \(\zeta\in\CC^n\) we have \(|\hat w(t,\zeta)|\le m(t)e^{R|\im\zeta|}\), \(|\hat f(t,\zeta)|\le e^{R|\im\zeta|}\) and, for real \(\zeta\), \(|\hat f(t,\zeta)|\le C(1+|\zeta|)^{-n-1}\). From \(\partial_t\hat w+Q(t,\zeta)\hat w=\hat f\) it follows that for all \(t,t'\in(a,a_1]\)
\begin{equation}\label{e:duhamel}
\hat w(t,\zeta)=U(t,t',\zeta)\,\hat w(t',\zeta)+\int_{t'}^tU(t,r,\zeta)\,\hat f(r,\zeta)\,dr .
\end{equation}

(1) \emph{One step.} Let \(0<T\le1\), and let \(t-T\) and \(t+T\) belong to \((a,a_1]\). Let \(H\ge e\) be a number with \(m(t-T)\le H\) and \(m(t+T)\le H\). We show that
\begin{equation}\label{e:onestep}
\ln m(t)\le\tfrac14\ln H+C\,T^{-\gamma} .
\end{equation}
Let \(\theta\in\RR^n\) with \(|\theta|=1\), and let \(h(z)=\hat w(t,z\theta)\). This is an entire function of exponential type. We use \eqref{e:duhamel} with \(t'=t-T\) in the sectors \(|\arg z-j\pi/(2b)|\le\eps_0\) with even \(j\), and with \(t'=t+T\) in those with odd \(j\). By Lemma~\ref{lem:symbol}
\begin{equation}\label{e:raybound}
|h(z)|\le C\,e^{R|z|}\bigl(H\,e^{-cT|z|^{2b}}+1\bigr)
\end{equation}
in all these sectors. Let \(\Lambda=(\ln H/(cT))^{1/(2b)}\). For \(|z|\ge\Lambda\) the bracket is at most \(2\). So on the boundary rays of the other sectors we have
\begin{equation}\label{e:boundary}
\ln|h(z)|\le C+R|z|\ \ (|z|\ge\Lambda),\qquad\ln|h(z)|\le C+R|z|+\ln H\ \ (|z|\le\Lambda) .
\end{equation}
Let \(\Sigma\) be one of these sectors, \(\varphi\) its middle direction, \(\sigma=\frac\pi{2b}-2\eps_0<\frac\pi2\) its opening, and \(p=\frac\pi\sigma>2b\). The function \(\re(ze^{-i\varphi})\) is harmonic and at least \(|z|\cos\frac\sigma2\) in \(\Sigma\). The map \(z\mapsto(ze^{-i\varphi})^p\) maps \(\Sigma\) onto the half-plane \(\re z'>0\). Let \(q\) be the bounded harmonic function in \(\Sigma\) that is \(1\) on the part \(|z|<\Lambda\) of the boundary and \(0\) on the part \(|z|>\Lambda\). By Poisson's formula in the half-plane \(q(z)\le\frac8\pi(\Lambda/|z|)^p\) for \(|z|^p\ge2\Lambda^p\). By the Phragm\'en--Lindel\"of principle
\[
\ln|h(z)|\le C+\frac R{\cos(\sigma/2)}\re(ze^{-i\varphi})+q(z)\ln H\qquad(z\in\Sigma) ,
\]
because this is true on the boundary, and \(h\) is of exponential type and \(1<p\). We choose \(K\) with \(K^p\ge2\) and \(\frac8\pi K^{-p}\le\frac18\). Then \(\ln|h(z)|\le C+CK\Lambda+\frac18\ln H\) for all \(z\) with \(|z|=K\Lambda\), and by the maximum principle for all \(|z|\le K\Lambda\).

This is true for all \(\theta\). So the integral of \(|\hat w(t,\xi)|\) over the real \(\xi\) with \(|\xi|\le K\Lambda\) is at most \(\exp(C+C\Lambda+\frac18\ln H)\). For the other real \(\xi\) we use \eqref{e:duhamel} with \(t'=t-T\). There \(|\hat w(t,\xi)|\le CHe^{-cT|\xi|^{2b}}+C(1+|\xi|)^{-n-1}\), and \(He^{-cT|\xi|^{2b}}\le e^{-c'T|\xi|^{2b}}\) with \(c'=c(1-K^{-2b})\), because \(cT|\xi|^{2b}\ge K^{2b}\ln H\). So the integral over these \(\xi\) is at most \(C\,T^{-n/(2b)}\). By Fourier's inversion formula we get
\[
m(t)\le C\sup_x|w(t,x)|\le\exp\bigl(C+C\Lambda+\tfrac18\ln H\bigr)+C\,T^{-n/(2b)} .
\]
Since \(\Lambda=(cT)^{-1/(2b)}(\ln H)^{1/(2b)}\), Young's inequality gives \(C\Lambda\le\frac18\ln H+C'T^{-\gamma}\). This proves \eqref{e:onestep}.

(2) \emph{All times.} Let \(\ell(t)=\max(1,\ln m(t))\). Let \(a<t_0<a_1\), and let \(G\) be the supremum of \((t-t_0)^\gamma\ell(t)\) over all \(t\in(t_0,a_1]\). It is finite, because \(w\) is smooth on \([t_0,a_1]\times\RR^n\). Let \(t_0<t\le t_1=t_0+\frac45(a_1-t_0)\) and \(T=\frac14(t-t_0)\). Then \(t+T\le a_1\) and \(t-T>t_0\), and \(\ell(t\pm T)\) is at most \(\frac43G(t-t_0)^{-\gamma}\), because \(\gamma\le1\). So \eqref{e:onestep} gives \((t-t_0)^\gamma\ell(t)\le\frac13G+C\). For \(t_1<t\le a_1\) we use that \(m(t)\le C(m(t_1)+1)\). This follows from the formula
\[
w(t,x)=\int E(t,x;t_1,y)\,w(t_1,y)\,dy+\int_{t_1}^t\!\int E(t,x;r,y)f(r,y)\,dy\,dr
\]
and Lemma~\ref{lem:timefacts}(a). So \(\ell(t)\le\ell(t_1)+C\) and \((t-t_0)^\gamma\ell(t)\le\frac54((t_1-t_0)^\gamma\ell(t_1)+C)\le\frac5{12}G+C\). Together we have \(G\le\frac5{12}G+C\), and hence \(G\le C\) with a number that does not depend on \(t_0\) and \(w\). For \(t_0\to a\) we get the lemma.
\end{proof}

\subsection{The condition is necessary}\label{sec:necessary}

Let \(S\), \(C_0\), \(t_0\), \(\chi\) and \(\eps\) be as in Lemma~\ref{lem:cutoff}. We may assume that \(\eps<\frac12\). Let \(I=[t_0-\eps,t_0+\eps]\) and \(x_0\in C_0\). We show that the solution \(u=E(\,\cdot\,;t_0,x_0)\) in \(Y\) is not a limit of functions \eqref{e:poles}. Suppose that functions \(v_1,v_2,\dots\) of the form \eqref{e:poles} converge to \(u\) in \(C^\infty(Y)\). They are solutions near \(I\times\supp\chi\). Let \(w=\chi(v_j-v_l)\). Then \(Pw=[Q(t,D_x),\chi](v_j-v_l)\). The support of \(Pw\) is contained in \(\RR\times\supp d\chi\), and for \(t\in I\) this function converges to \(0\) uniformly with all derivatives for \(j,l\to\infty\). By Lemma~\ref{lem:growth} on \(I\) the integral of \(|w(t,x)|\) over \(x\) converges to \(0\) uniformly for \(|t-t_0|\le\frac\eps2\). So \(\chi v_j\) converges for these \(t\) uniformly in the norm of \(L^1(\RR^n)\) to a function \(\bar w\), and \(P\bar w=[Q(t,D_x),\chi]u\).

Let \(g=\chi u-\bar w\) for \(|t-t_0|<\frac\eps2\). By Lemma~\ref{lem:timefacts}(a) \(g\) is a locally integrable function. We have \(Pg=\chi\,\delta_{(t_0,x_0)}=\delta_{(t_0,x_0)}\). For \(t\ne t_0\) \(g\) is a solution, so it is smooth and analytic in \(x\). Since \(g(t,x)=0\) for \(x\notin\supp\chi\), we have \(g=0\) for \(t\ne t_0\). So \(g=0\) almost everywhere and \(Pg=0\). This is a contradiction.

\subsection{A solution and a dual solution near a critical time}\label{sec:flat}

\begin{lemma}\label{lem:flat}
Let \(a<a_1\le a+1\) and \(\chi\in C_c^\infty(\RR^n)\). Let \(g\) be a solution of \(P'g=0\) in an open set that contains \([a,a_1]\times\supp\chi\), with \(g(a,x)=0\) for \(x\) near \(\supp\chi\). Let \(u\) be a solution of \(Pu=0\) in an open set that contains \((a,a_1]\times\supp\chi\) and \([a,a_1]\times\supp d\chi\). Then \(\int\chi(x)\,g(t,x)\,u(t,x)\,dx\to0\) for \(t\to a\), \(t>a\).
\end{lemma}

\begin{proof}
By \eqref{e:analytic} there is a \(C_1\ge1\) with \(|\partial_x^\alpha g|\le C_1^{|\alpha|+1}|\alpha|!\) on \([a,a_1]\times\supp\chi\) for all \(\alpha\). The function \(P(\chi u)=[Q(t,D_x),\chi]u\) and its derivatives are bounded for \(a<t\le a_1\), because \([a,a_1]\times\supp d\chi\) is a compact set in which \(u\) is smooth. So by Lemma~\ref{lem:growth}, applied to a multiple of \(\chi u\), there is a \(C_2>0\) with
\begin{equation}\label{e:growthofu}
\int|\chi(x)u(t,x)|\,dx\le\exp\bigl(C_2(t-a)^{-\gamma}\bigr)\qquad(a<t\le a_1) .
\end{equation}
Let \(0<\delta<a_1-a\). For \(a\le s\le a_1-\delta\) and \(\alpha\in\ZZ_{\ge0}^n\) let
\[
\Psi_\alpha(s)=\int\chi(x)\,D_x^\alpha g(s,x)\,u(s+\delta,x)\,dx .
\]
Then \(\Psi_\alpha(a)=0\). We have \(\partial_sg=Q(s,-D_x)g\) and \(\partial_tu=-Q(t,D_x)u\). By partial integration
\begin{equation}\label{e:derivative}
\Psi_\alpha'(s)=-\sum_{|\beta|\le2b}(-1)^{|\beta|}\bigl(a_\beta(s+\delta)-a_\beta(s)\bigr)\Psi_{\alpha+\beta}(s)-r_\alpha(s) ,
\end{equation}
where \(r_\alpha(s)\) is the integral of the product of \(u(s+\delta,\cdot)\) and the function \([Q(s+\delta,-D_x),\chi]D_x^\alpha g(s,\cdot)\). The support of this function is contained in \(\supp d\chi\), and it contains derivatives of \(D_x^\alpha g\) of order less than \(2b\). Hence there is a \(C_3\) with \(|r_\alpha(s)|\le C_3C_1^{|\alpha|}(|\alpha|+2b)!\) for all \(\alpha\), \(s\) and \(\delta\). By \eqref{e:growthofu} and \(s+\delta-a\ge\delta\) we have \(|\Psi_\alpha(s)|\le C_1^{|\alpha|+1}|\alpha|!\exp(C_2\delta^{-\gamma})\). The sum of the absolute values of the coefficients in \eqref{e:derivative} is at most \(C\delta\).

Let \(0<h<a_1-a\) and \(0<\delta\le a_1-a-h\). We integrate \eqref{e:derivative} from \(a\) to \(s\), put the result into the right side of \eqref{e:derivative}, and do this \(k\) times. This gives
\[
\Bigl|\Psi_0(a+h)+\int_a^{a+h}r_0(s)\,ds\Bigr|\le\sum_{j=1}^{k-1}\frac{(C\delta)^jh^{j+1}}{(j+1)!}\max_{|\alpha|\le2bj}\sup|r_\alpha|+\frac{(C\delta)^kh^k}{k!}\max_{|\alpha|\le2bk}\sup|\Psi_\alpha| .
\]
We have \((2bj+2b)!/(j+1)!\le C^{j}j^{(2b-1)j}\) for \(j\ge1\). So there is a \(C_4\ge1\) that does not depend on \(\delta\), \(h\) and \(k\) such that the right side is at most
\begin{equation}\label{e:twoterms}
C_4\sum_{j=1}^{k-1}(C_4\delta h\,j^{2b-1})^j+C_4\exp(C_2\delta^{-\gamma})\,(C_4\delta h\,k^{2b-1})^k .
\end{equation}
Let \(k\) be the integral part of \((eC_4\delta h)^{-\gamma}\). Since \(\gamma(2b-1)=1\), we have \(C_4\delta h\,j^{2b-1}\le e^{-1}\) for \(j\le k\). For \(\delta\to0\) every term of the sum tends to \(0\), and it is at most \(e^{-j}\). So the sum tends to \(0\). The last term is at most
\[
C_4\exp\bigl(C_2\delta^{-\gamma}-k\bigr)\le C_4\exp\bigl(1+C_2\delta^{-\gamma}-(eC_4h)^{-\gamma}\delta^{-\gamma}\bigr) .
\]
If \(h\) is so small that \((eC_4h)^{-\gamma}\ge2C_2\), then this tends to \(0\) for \(\delta\to0\). On the left side \(\Psi_0(a+h)\) tends to \(\int\chi(x)g(a+h,x)u(a+h,x)\,dx\). The functions \(r_0\) are bounded independently of \(\delta\), and for every \(s>a\) they converge. So for all small \(h>0\)
\[
\Bigl|\int\chi(x)\,g(a+h,x)\,u(a+h,x)\,dx\Bigr|\le C_3(2b)!\,h ,
\]
and this tends to \(0\) for \(h\to0\).
\end{proof}

\subsection{Proof of Proposition~\ref{prop:dual}}\label{sec:sufficient}

Let \(\mu\), \(\nu\) and \(u\) be as in the proposition. Since \(\mu=0\) outside of \(Y\), the function \(\mu u\), extended by \(0\), is defined for all \((t,x)\). We show that
\[
\Phi(t)=\int\mu(t,x)\,u(t,x)\,dx
\]
exists for all \(t\), that \(\Phi\) is continuously differentiable, and that \(\Phi'(t)=-\int\nu(t,x)\,u(t,x)\,dx\). Since \(\Phi\) has a compact support, it follows that \(\int\nu u\,dx\,dt=0\).

\emph{Division of the slice.} We fix a time \(a\). Let \(V\) be a closed ball in \(\RR^n\) whose interior contains all \(x\) with \((t,x)\in\supp\mu\) for some \(t\). The set \(B=V\setminus Y_a\) is compact and does not meet \(K_a\). So only finitely many connected components \(G_1,\dots,G_l\) of \(\RR^n\setminus K_a\) meet \(B\), and the sets \(B\cap G_i\) are compact. We choose compact connected sets \(M_i\subset G_i\) that contain a neighbourhood of \(B\cap G_i\). Let \(\chi_i\in C_c^\infty(\RR^n)\) be \(1\) near \(B\cap G_i\), with a support in the interior of \(M_i\), and let \(\chi_0=1-\sum_{i\ge1}\chi_i\). The compact set \(\{a\}\times(V\cap\supp\chi_0)\) is contained in \(Y\). So there is an open interval \(I\) that contains \(a\) with
\begin{equation}\label{e:slab}
\overline I\times(V\cap\supp\chi_0)\subset Y,\qquad(\overline I\times M_i)\cap K=\varnothing\quad(1\le i\le l) .
\end{equation}
Let \(\Phi_i(t)=\int\chi_i\mu u\,dx\) for \(t\in I\). At all times \(t\) at which the functions are smooth we have \(\partial_t\mu=Q(t,-D_x)\mu-\nu\) and
\begin{equation}\label{e:flux}
\Phi_i'(t)=f_i(t)-\int\chi_i\nu u\,dx,\qquad f_i(t)=-\int u\,[Q(t,-D_x),\chi_i]\mu\,dx .
\end{equation}
Since \(\supp d\chi_i\subseteq\supp\chi_0\), the functions \(f_i\) are defined and continuous in \(I\) by \eqref{e:slab}, and \(\sum_{i\ge0}f_i=0\). In the same way \(\Phi_0\) is continuously differentiable in \(I\), and \(\Phi_0'=f_0-\int\nu u\,dx\), because \(\nu=0\) on \(I\times\supp\chi_i\) for \(i\ge1\).

\emph{The other parts.} Let \(i\ge1\), and let \(T_i\) be the set of all \(t\in I\) with \(\{t\}\times M_i\subseteq\cZ\). It is closed in \(I\), and it contains \(a\), because \(M_i\) contains a point of \(B\). For \(t\in T_i\) we have \(\Phi_i(t)=f_i(t)=0\). If \(M_i\) is not contained in the interior of \(V\), then every \(\{t\}\times M_i\) with \(t\in I\) contains a point near which \(\mu=0\), and so \(T_i=I\) by Lemma~\ref{lem:zeros}. Then \(\Phi_i=f_i=0\) in \(I\). Now let \(M_i\subset V\). If \(t\in I\setminus T_i\), then by Lemma~\ref{lem:zeros} \(\{t\}\times M_i\) does not meet \(\cZ\), and so it is contained in \(Y\). Hence \(\Phi_i\) is continuously differentiable in \(I\setminus T_i\) with \(\Phi_i'=f_i\). Let \(J_0\) be a connected component of \(I\setminus T_i\). We show that
\begin{equation}\label{e:ends}
\Phi_i(t)\to0\quad\text{if \(t\in J_0\) tends to an end point of \(J_0\) that belongs to \(T_i\).}
\end{equation}
For the left end point this is Lemma~\ref{lem:flat} with \(\chi=\chi_i\) and \(g=\mu\). Let \(t\) tend to the right end point. The function \(P(\chi_iu)\) is bounded for \(t\in J_0\). From the formula with \(E\) in the second step of the proof of Lemma~\ref{lem:growth} we see that the integral of \(|\chi_iu|\) over \(x\) remains bounded. Since \(\mu(t,\cdot)\to0\) uniformly on \(M_i\), \eqref{e:ends} follows.

By \eqref{e:ends} the integral of \(f_i\) over \(J_0\) is \(0\) if both end points of \(J_0\) belong to \(T_i\). Since \(f_i=0\) on \(T_i\), we get \(\Phi_i(t)-\Phi_i(t')=\int_{t'}^tf_i(r)\,dr\) for all \(t',t\in I\). So \(\Phi_i\) is continuously differentiable in \(I\) with \(\Phi_i'=f_i\). The sum over all \(i\ge0\) gives \(\Phi'=-\int\nu u\,dx\) in \(I\). \qed

\section{Coefficients that depend on the time: systems}\label{sec:systems}

In this section \(P\) is as in (B) with arbitrary \(N\). The solutions \(u\) of \(Pu=0\) are columns. It is convenient to write the solutions \(g\) of \(P'g=0\), and also \(\mu\) and \(\nu\), as rows. Then \(P'g=0\) is the equation \(\partial_tg=\sum_\beta(-1)^{|\beta|}D_x^\beta g\,a_\beta(t)\), the formula \eqref{e:mu} is \(\mu(q)=\int\nu(z)E(z;q)\,dz\), and \(gu\) is the product of a row and a column.

\emph{What remains true.} First we suppose only that \(P\) is parabolic in the sense of Petrowsky, that is, for \(\xi\in\RR^n\setminus\{0\}\) all eigenvalues of \(Q_{2b}(t,\xi)\) have positive real parts. This follows from \eqref{e:sameray}. If all eigenvalues of a matrix \(B\) have positive real parts, then \(G=\int_0^\infty e^{-\sigma B^*}e^{-\sigma B}\,d\sigma\) is a positive definite matrix with \(B^*G+GB=I\), and \(G\) depends smoothly on \(B\). For the proof of Lemma~\ref{lem:symbol} we take the matrices \(G(r)\) that belong to \(B=e^{i\psi}Q_{2b}(r,\theta)\). With \(\zeta=z\theta\) or \(\zeta=\xi_0+z\theta\) and \(V(r)=U(r,s,\zeta)\) the derivative of \(\langle G(r)V(r)y,V(r)y\rangle\), \(y\in\CC^N\), multiplied by \(\kappa\), is at most \(-c|z|^{2b}|V(r)y|^2\) for large \(|z|\), because the terms of lower order and the derivative of \(G\) are small in comparison. This gives the lemma. In the same way we get \(|U(t,s,\xi+i\eta)|\le C\exp\bigl((t-s)(-c|\xi|^{2b}+C|\eta|^{2b})\bigr)\) for \(s\le t\) in \(J\), first for \(|\xi|\ge C|\eta|\) with the matrices \(G\) for \(B=Q_{2b}(r,\xi/|\xi|)\), and then for all \(\xi\) and \(\eta\). So \eqref{e:kernelbound} is true. In Lemma~\ref{lem:timefacts}(a) the equation with \(P'\) holds for the rows of \(E(z;\,\cdot\,)\), because \(\partial_sU(t,s,\zeta)=U(t,s,\zeta)Q(s,\zeta)\). In Lemma~\ref{lem:timefacts}(c) \(\hat\nu(t,\zeta)\) stands on the left side of \(U(t,s,\zeta)\) in \eqref{e:twointegrals}. With these changes the proofs in Section~\ref{sec:time} remain valid, except the one of Lemma~\ref{lem:flat}; in Section~\ref{sec:necessary} we take the first column of \(E(\,\cdot\,;t_0,x_0)\). It remains to prove Lemma~\ref{lem:flat}.

\emph{The idea.} Let \(p\) belong to the time \(a\) in \eqref{e:sameray}. We extend \(\chi u\) to a function \(w\) and consider \(W_\eps(t,\cdot)=e^{-\eps p(D_x)}w(t,\cdot)\) for \(\eps\to0\). The operator \(e^{-\eps p(D_x)}\) commutes with \(P\), and \(W_\eps\) has no singularity at the time \(a\). So everything follows if \(W_\eps\) is bounded near \(\supp d\chi\) independently of \(\eps\). For a fixed point \(x\) we look at \(z=W_\eps(t,x)\) as a function of \(\eps\) and \(t\). If \(Q(t,D_x)=A\,p(D_x)\) with a matrix \(A\), then \(\partial_tz=A\,\partial_\eps z\). This is a hyperbolic system, because the eigenvalues of \(A\) are positive. Hence \(z\) is determined by the values \(u(r,x)\) at \(\eps=0\) and later times \(r\), and these are bounded. In general there are error terms with derivatives with respect to \(x\), and we repeat the argument for them, as in Section~\ref{sec:flat}.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:flat}} for systems with \eqref{e:sameray}]
(1) \emph{Preparation.} Let \(p\) and \(m_1,\dots,m_N\) belong to \(t=a\), and let \(Q_0=Q_{2b}(a,D_x)\). Let \(F=\supp d\chi\), and let \(F_r\) be the set of all \(x\in\RR^n\) whose distance from \(F\) is at most \(r\). Let \(d\in(0,1)\) be so small that \(u\) is a solution near \([a,a_1]\times F_{4d}\). We choose \(\chi_1\in C_c^\infty(\RR^n)\) that is \(1\) near \(\supp\chi\cup F_{2d}\), with a support in the interior of \(\supp\chi\cup F_{4d}\). Let \(w=\chi_1u\) and \(f=Pw=[Q(t,D_x),\chi_1]u\) for \(a<t\le a_1\). Then \(f\) is smooth up to \(t=a\), and it vanishes near \(\supp\chi\cup F_{2d}\). In the following \(c\) and \(C\) do not depend on \(t\) and \(\eps\). We need three estimates for \(a<t\le a_1\):
\begin{gather}
\int|w(t,x)|\,dx\le\exp(C(t-a)^{-\gamma}),\label{e:sone}\\
|\hat w(t,\xi)|\le Ce^{C|\xi|}\quad(\xi\in\RR^n),\qquad|g(t,x)|\le C\exp(-c(t-a)^{-\gamma})\quad(x\in\supp\chi) .\label{e:stwo}
\end{gather}
The first one is Lemma~\ref{lem:growth}. For the second one let \(\theta\in\RR^n\) with \(|\theta|=1\). On the two rays \(\arg z=\pm(\frac\pi{2b}-\eps_0)\) we have \(|\hat w(t,z\theta)|\le Ce^{C|z|}\) by \eqref{e:duhamel} with \(t'=a_1\) and Lemma~\ref{lem:symbol}. The sector between them that contains the positive real axis has an opening smaller than \(\pi\), and \(\hat w(t,z\theta)\) is of exponential type in \(z\). So the Phragm\'en--Lindel\"of principle gives the estimate with a number \(C\) that does not depend on \(t\). The third one follows from \(g(a,\cdot)=0\). We express \(\partial_tg\) by derivatives with respect to \(x\) and integrate \(k\) times. By \eqref{e:analytic} \(|g|\le C(C(t-a))^k(2bk)!/k!\le C(C(t-a)k^{2b-1})^k\), and we choose \(k\) like a small multiple of \((t-a)^{-\gamma}\).

(2) \emph{Regularization.} Let \(K_\eps(x)=(2\pi)^{-n}\int e^{i\langle x,\xi\rangle-\eps p(\xi)}\,d\xi\) and \(W_\eps(t,\cdot)=K_\eps*w(t,\cdot)\) for \(0<\eps\le1\). As in \eqref{e:kernelbound} we have for \(x\in\CC^n\)
\begin{equation}\label{e:kernelq}
|\partial_x^\alpha K_\eps(x)|\le C_\alpha\,\eps^{-\frac{n+|\alpha|}{2b}}\exp\Bigl(-c\Bigl(\frac{|\re x|^{2b}}\eps\Bigr)^\gamma+C\Bigl(\frac{|\im x|^{2b}}\eps\Bigr)^\gamma\Bigr) .
\end{equation}
We show that there is an \(h>0\) such that for all small \(\eps\)
\begin{align}
&\Bigl|\int\chi gW_\eps\,dx\Bigr|\le C\exp(-\eps^{-\gamma})&&(a<t\le a+h\eps),\label{e:sthree}\\
&|\partial_x^\alpha W_\eps(t,x)|\le C&&(x\in F,\ |\alpha|<2b,\ a+h\eps\le t\le a_1) .\label{e:sfour}
\end{align}
This implies the lemma. The function \(PW_\eps=K_\eps*f\) is bounded. So the derivative of \(\int\chi gW_\eps\,dx\) with respect to \(t\) is the sum of a bounded function and an integral over \(F\) that contains derivatives of \(W_\eps\) of order less than \(2b\). Hence \(|\int\chi gW_\eps\,dx|\le C(t-a)+C\exp(-\eps^{-\gamma})\) for \(t\ge a+h\eps\). For \(\eps\to0\) the functions \(W_\eps(t,\cdot)\) converge to \(w(t,\cdot)\) uniformly, and we get \(|\int\chi gu\,dx|\le C(t-a)\).

By \eqref{e:stwo} we have \(|W_\eps(t,x)|\le C\int e^{C|\xi|-c\eps|\xi|^{2b}}\,d\xi\le\exp(C'\eps^{-\gamma})\) for all \(x\) and all \(t\in(a,a_1]\), and \(|g|\le C\exp(-ch^{-\gamma}\eps^{-\gamma})\) for \(t\le a+h\eps\). This gives \eqref{e:sthree} if \(h\) is small. We fix such an \(h\). Let \(\psi\) be a test function that is \(1\) near \(F_d\), with a support in the interior of \(F_{2d}\). The derivatives of \(K_\eps*(\psi w)\) are bounded, because \(\psi w=\psi u\). For \(x\in F\) the derivatives of \(K_\eps*((1-\psi)w)\) are at most \(C\exp(-c\eps^{-\gamma}+C(t-a)^{-\gamma})\) by \eqref{e:kernelq} and \eqref{e:sone}. So there is an \(H\) such that \eqref{e:sfour} is true for \(t\ge a+H\eps\).

(3) \emph{The times between \(a+h\eps\) and \(a+H\eps\).} Let \(t\) be such a time. Let \(\Omega_\rho\) be the set of all \(x\in\CC^n\) for which \(\re x\) has a distance of at most \(\rho\) from \(F\) and \(|\im x|\le\rho\). Let \(m_-\) be the smallest of the numbers \(m_j\), and let \(\mathcal D\) be the triangle of all \((\tau,r)\) with \(\tau\ge0\), \(r\ge t\) and \(r+\tau/m_-\le t+\eps/m_-\). For \((\tau,r)\in\mathcal D\) let \(z(\tau,r,x)=(K_\tau*w(r,\cdot))(x)\) if \(\tau>0\), and \(z(0,r,x)=u(r,x)\). If \(\rho\) is small, then \(z\) is continuous in \(\mathcal D\times\Omega_\rho\) and holomorphic in \(x\), and
\begin{equation}\label{e:sfive}
|z|\le C\Bigl(1+\int|w(r,y)|\,dy\Bigr)\le\exp(C\eps^{-\gamma}) .
\end{equation}
In fact, by Lemma~\ref{lem:timefacts}(b) \(u(r,\cdot)\) is holomorphic and bounded for \(\re y\in F_{2d}\) and \(|\im y|\le\rho\), independently of \(r\in[a,a_1]\). So in the integral \(\int K_\tau(x-y)w(r,y)\,dy\) we can replace \(y\) by \(y+i\psi(y)\im x\). Where \(\psi(y)=1\), the argument of \(K_\tau\) becomes real. At the other points its real part is at least \(d-\rho\), and its imaginary part is at most \(\rho\), so that the exponent in \eqref{e:kernelq} is negative.

For \(\tau>0\) we have \(\partial_\tau z=-p(D_x)z\) and \(\partial_rz=-Q(r,D_x)z+f_\tau\) with \(f_\tau=K_\tau*f(r,\cdot)\). The functions \(f_\tau\) and their derivatives with respect to \(x\) are bounded in \(\mathcal D\times\Omega_\rho\), because \(f=0\) near \(F_{2d}\). Let \(R(r,D_x)=Q(r,D_x)-Q_0\). The coefficients of its terms of order \(2b\) are at most \(C\eps\), because \(r-a\le C\eps\). Let \(\Pi_0=I\) and \(\Pi_j=\prod_{i\le j}(m_i\,p(D_x)-Q_0)\). Then \(\Pi_N=0\) by \eqref{e:sameray} and the theorem of Cayley and Hamilton. The operators \(\Pi_j\) commute with \(Q_0\) and \(p(D_x)\). So the functions \(z_j=\Pi_jz\) satisfy \(z_N=0\) and
\[
(\partial_r-m_{j+1}\partial_\tau)z_j=z_{j+1}+\Pi_j(f_\tau-Rz)\qquad(0\le j<N) .
\]
For a function \(v\) in \(\mathcal D\) let \(\mathcal T_jv(\tau,r)=\int_0^{\tau/m_j}v(\tau-m_js,r+s)\,ds\). The points \((\tau-m_js,r+s)\) belong to \(\mathcal D\), and for \(s=\tau/m_j\) the first coordinate is \(0\). Hence
\[
z_j(\tau,r,\cdot)=(\Pi_ju)(r+\tau/m_{j+1},\cdot)-\mathcal T_{j+1}\bigl(z_{j+1}+\Pi_j(f_\tau-Rz)\bigr) .
\]
We insert these \(N\) equations into each other and get
\[
z=Z+\mathcal Kz,\qquad\mathcal Kv=\sum_{j=0}^{N-1}(-1)^j\,\mathcal T_1\cdots\mathcal T_{j+1}\,\Pi_jRv ,
\]
where \(Z\) contains only the functions \(\Pi_ju\) and \(\Pi_jf_\tau\). We make \(\rho\) a little smaller. Then \(|Z|\le C\) in \(\mathcal D\times\Omega_\rho\).

We have \(z=\sum_{k<l}\mathcal K^kZ+\mathcal K^lz\) for all \(l\). Let \(v\) be holomorphic in \(x\) with \(|v|\le M\) in \(\mathcal D\times\Omega_\rho\). For \(k\ge1\) the function \(\mathcal K^kv\) is a sum of at most \(C^k\) terms. A term contains \(L\) integrations, \(k\le L\le Nk\), and together they are an integral over a set of the volume at most \((C\eps)^L/L!\). Let \(k'\) of the \(k\) factors \(R\) be replaced by a term of order less than \(2b\), and the others by terms of order \(2b\). Then the coefficient is at most \(C^k\eps^{k-k'}\), and the order of the derivatives with respect to \(x\) is at most \(2bL-k'\). By Cauchy's estimates the term is in \(\mathcal D\times\Omega_{\rho/2}\) at most
\[
\frac{(C\eps)^L}{L!}\,\eps^{k-k'}(CL)^{2bL-k'}M\le(C\eps L^{2b-1})^L\Bigl(\eps+\frac1L\Bigr)^kM .
\]
For \(k\le\eps^{-\gamma}\) we have \(\eps L^{2b-1}\le N^{2b-1}\), and so \(|\mathcal K^kv|\le(C(\eps+\frac1k))^kM\) there. Let \(l\) be the integral part of \(\eps^{-\gamma}\). For \(v=Z\) we see that the sum over \(k<l\) is bounded. For \(v=z\) we use \eqref{e:sfive}. Since \(\eps+\frac1l\le3\eps^\gamma\), we get \(|\mathcal K^lz|\le(C\eps^\gamma)^l\exp(C\eps^{-\gamma})\), and this tends to \(0\) for \(\eps\to0\). So \(W_\eps(t,x)=z(\eps,t,x)\) is bounded for \(x\in\Omega_{\rho/2}\), and \eqref{e:sfour} follows from Cauchy's estimates.
\end{proof}

For \(N=1\) the condition \eqref{e:sameray} is always satisfied, and this is another proof of Lemma~\ref{lem:flat}.

\section{More general coefficients}\label{sec:open}

For all systems that are parabolic in the sense of Petrowsky the condition in Theorem~\ref{thm:main} is necessary, see the beginning of Section~\ref{sec:systems}. It is also sufficient if the differences \(a_\beta(t)-a_\beta(s)\) commute with all matrices \(a_\alpha(r)\), because then the proof in Section~\ref{sec:flat} remains valid. We do not know whether it is sufficient for all these systems. Without \eqref{e:sameray} we have no operator \(e^{-\eps p(D_x)}\) that commutes with \(P\) and leads to a hyperbolic system in \(\eps\) and \(t\).

If the coefficients depend on \(x\), then the condition is in general not sufficient, because unique continuation can fail. By a theorem of Pli\'s \cite[Theorem~13.6.15 and its proof]{HorII} there are an elliptic operator \(A(x,D)\) of order \(4\) in \(\RR^3\) with smooth coefficients, whose principal symbol has a positive real part for \(\xi\in\RR^3\setminus\{0\}\), and a function \(v\ne0\) in \(C_c^\infty(\RR^3)\) with \(A(x,D)v=0\). Let \(P\) be the parabolic operator with \(P'=-\partial_t+A(x,D)\). We choose a point \(x_0\) with \(v(x_0)\ne0\) and a \(\theta\in C_c^\infty(\RR)\) that is \(1\) near \(0\). Let \(X=\RR\times\RR^3\), and let \(Y\) be \(X\) without a closed half-line in \(\{0\}\times\RR^3\) that begins at \((0,x_0)\). Then the condition in Theorem~\ref{thm:main}(a) is satisfied. The function \(\nu=P'(\theta v)=-\theta'v\) belongs to \(C_c^\infty(Y)\) and is orthogonal to all solutions in \(X\). But the fundamental solution \(u\) of \(P\) with the pole \((0,x_0)\) is a solution in \(Y\), and \(\int\nu u\,dx\,dt=v(x_0)\ne0\). So \(u\) is not a limit of solutions in \(X\). We do not know whether the condition is sufficient for arbitrary open sets \(X\) and \(Y\) if the solutions of \(P'g=0\) have the property of unique continuation with respect to \(x\) that is supposed in \cite{SV24}.

\end{document}